\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The Feder-Mihail property fails for uniform forests of complete bipartite graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\title{The Feder--Mihail property fails for uniform forests of complete bipartite graphs}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Choose a forest uniformly from all acyclic edge sets of \(K_{3,20}\).
The increasing event that some vertex on the larger side has degree
three lowers the inclusion probability of every edge. By symmetry it
suffices to compare mean forest sizes, which we do by counting the ways
to connect the three vertices on the smaller side. This disproves
parts (b) and (c) of Kahn and Neiman's Conjecture~15. By Schubr's
three-terminal theorem the law is Rayleigh, disproving (a) as well.
For \(K_{3,k}\) we find exactly when a common edge weight gives this
obstruction.
\end{abstract}

\section{The question and the example}
Let \(X\) be a random subset of a finite nonempty set \(E\) and write
\(\eta_e=\ind_{\{e\in X\}}\). Its law has the \emph{Feder--Mihail property}
if for every increasing event \(\A\subseteq 2^E\) there is an \(e\in E\) with
\(\Cov(\ind_{\A}(X),\eta_e)\geq 0\).
For a random set of fixed size the covariances sum to zero, so the
property is automatic. What if the size can vary? Kahn and Neiman
conjectured the property for weighted spanning forests and, more
generally, for weighted matroid independent sets
\cite[pp.~6--8, Conjecture~15(b),(c)]{KN}. Each admissible set \(F\)
receives mass proportional to \(\prod_{e\in F} w_e\). Finite positive
weights suffice for our examples.

Let \(G=K_{3,k}\) with vertex classes \(L,R\) of sizes \(3,k\),
respectively, where \(k\geq 2\). On \(E=E(G)\), put
\[
 \A=\{F\subseteq E:\text{ some }v\in R
                  \text{ has all three incident edges in }F\}.
\]
This event is increasing on the full cube, since adding edges preserves
any such triple. Give each spanning forest \(F\) probability proportional
to \(t^{|F|}\), where \(t>0\). Here every acyclic edge set is allowed,
including the empty set, with isolated vertices retained.

\begin{theorem}\label{thm:main}
For \(k=20\) and \(t=1\), every edge \(e\) satisfies
\[
 \Cov(\ind_{\A}(X),\eta_e)=-\frac{1}{181548}.
\]
In general, these covariances are all strictly negative if and only if
\begin{equation}\label{eq:range}
 k-1 > (3+t^{-1})^2\left(1+\frac{2t^{-1}+t^{-2}}{k}\right).
\end{equation}
\end{theorem}

The forests form the independent sets of the graphic matroid. Indeed,
they include the empty set and are closed under taking subsets.
If forests \(I,J\) satisfy \(|I|<|J|\), some edge of \(J\) joins distinct
components of \(I\). Otherwise \(J\) would have at most \(|C|-1\) edges
inside each component \(C\) of \(I\), giving \(|J|\leq |I|\) on summing.
Adding that edge to \(I\) preserves acyclicity. Thus the same example
disproves parts (b) and (c).

To connect \(L\), either one right vertex takes three edges or two
take two edges each. In the first case one extra right vertex is
free to be isolated. The second case has quadratically many choices
of vertices, against only \(k\) in the first. For fixed \(t\) and
large \(k\) this pushes the mean size above the mean given \(\A\).
By symmetry every edge then has negative covariance with \(\A\).

\newpage
\section{Counting forests}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write \(Z\) for the total weight and \(N\) for the weight in \(\A\).
A right vertex of degree zero or one contributes a factor \(C=1+3t\).
Its incident edges cannot participate in a cycle. The remaining vertices
on the right give exactly four possibilities.
\[
\begin{array}{lc}
\hline
\text{Degrees at least two on the right} & \text{Total weight}\\
\hline
\text{None}              & C^k\\
2                       & 3k t^2 C^{k-1}\\
3                       & k t^3 C^{k-1}\\
2,2                     & 3k(k-1)t^4 C^{k-2}\\
\hline
\end{array}
\]
Indeed, if \(m\) right vertices have degree at least two, the subforest
on these vertices and \(L\) has at most \(m+2\) edges. Hence the sum of
their degrees minus \(m\) is at most two. A single vertex of degree
two has three possible neighbor pairs. With two such vertices their
pairs must be distinct, since equal pairs give a four-cycle. Conversely,
distinct pairs give a path on five vertices. The last row therefore
has \(\binom{k}{2}\cdot 3\cdot 2\) choices before the low-degree vertices
are filled in.

Only the third row contributes to \(N\). For \(p(t)=\Pr_t(\A)=N/Z\),
the table yields
\[
 H(t):=\frac1{p(t)}
  =1+\frac{1+3t}{kt^3}+\frac3t+\frac{3(k-1)t}{1+3t}.
\]
In particular, the ratio of the last row to the third increases with
\(t\), and its derivative grows linearly with \(k-1\).
To see how this affects the edge probabilities, differentiate the
finite sums defining \(N\) and \(Z\). We get
\[
 \frac{t N'(t)}{Z(t)}=\E_t[\ind_{\A}(X)|X|],
 \qquad
 \frac{t Z'(t)}{Z(t)}=\E_t[|X|].
\]
Permutations within the two vertex classes preserve the law and the
event and act transitively on edges. Since \(|X|=\sum_e\eta_e\),
the quotient rule gives, for every \(e\),
\[
 3k\,\Cov_t(\ind_{\A}(X),\eta_e)
 =\Cov_t(\ind_{\A}(X),|X|)
 =t p'(t)=-t p(t)^2 H'(t).
\]
Now
\[
 H'(t)=\frac{3(k-1)}{(1+3t)^2}
       -\frac{3}{t^2}\left(1+\frac{2}{kt}+\frac{1}{kt^2}\right).
\]
Thus \(H'(t)>0\) is precisely \eqref{eq:range}.
At \(k=20,t=1\), we get \(p(1)=20/369\) and \(H'(1)=9/80\),
giving the stated covariance.
\end{proof}

At \(t=1\), condition \eqref{eq:range} becomes \(k^2-17k-48>0\),
or \(k\geq20\). For fixed \(k\) the right side of \eqref{eq:range} decreases strictly from
infinity to \(9\) as \(t\) increases. Thus this event witnesses failure
for some \(t>0\) exactly when \(k\geq11\).
These thresholds concern the specified event only.

\newpage
\section{The Rayleigh case}
Part (a) of Conjecture~15 asks for the same conclusion for Rayleigh
measures.
A law is \emph{Rayleigh} if each pair of distinct coordinates has
nonpositive covariance after every external field \cite[pp.~2--3]{KN}.
Such a field reweights sets by products of coordinate weights and allows
conditioning on prescribed coordinate values of positive joint probability.

\begin{corollary}\label{cor:ray}
The uniform forest law of \(K_{3,20}\) is Rayleigh and fails the
Feder--Mihail property. Thus Conjecture~15(a) also fails.
\end{corollary}

\begin{proof}
In Schubr's three-terminal theorem \cite[p.~2, Theorem~1.1]{S}, take
the background graph to consist of the three isolated terminals \(L\).
Add the independent sites \(R\), each joined to all terminals. Every
edge of \(K_{3,20}\) is an added edge, so the theorem gives nonpositive
covariance for any two distinct edges at arbitrary finite positive
weights. These realize all finite positive external fields on the
uniform forest law.

For a field fixing some edges present and others absent, give these
edges weights \(s\) and \(s^{-1}\), respectively, and keep the other
weights fixed. If \(d\) edges are fixed present, divide every mass by
\(s^d\) and let \(s\to\infty\). Exactly the forests satisfying all the
prescriptions retain positive mass. Their total limiting mass is
positive by hypothesis. Thus the normalized laws converge, and the
nonpositive covariances pass to the remaining coordinates by continuity.
The failure of the Feder--Mihail property follows from
Theorem~\ref{thm:main}.
\end{proof}

It matters here that the event treats all edges alike.
Kahn and Neiman \cite[p.~15]{KN} use the graph obtained by joining
the two vertices on the smaller side of \(K_{2,k}\), \(k\ge5\), to
show failure of the normalized matching property for uniform forests.
Their event is presence of the added edge, so it has positive covariance
with that edge's own indicator. Our event escapes this difficulty.

Since \(\A\) depends on every edge, our comparison does not test
negative association, which concerns increasing events on disjoint
sets of coordinates. The elementary proof of Theorem~\ref{thm:main}
is independent of \cite{S}.

\paragraph{Formal verification.}
The accompanying Lean~4 project verifies the counterexample to part~(c)
for the unit weights on a \(20\times 3\) array. Its independence predicate
uses the column conditions in the counting proof. It proves the three
matroid axioms directly, checks monotonicity on all subsets and computes
the covariance for each coordinate by finite counting.
The theorems are \texttt{MatroidFM.counterexample} and
\texttt{MatroidFM.covariance}. The graph interpretation, the variable-weight
calculation and the Rayleigh corollary are outside the formalization.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs in this paper,
wrote the manuscript and the Lean code, and conducted the internal reviews.
There has been no independent human verification.


\begin{thebibliography}{2}
\bibitem{KN}
J.~Kahn and M.~Neiman, Negative correlation and log-concavity,
\emph{Random Structures \& Algorithms} \textbf{37} (2010), 367--388.
Page and conjecture references follow
\href{https://arxiv.org/abs/0712.3507v3}{arXiv:0712.3507v3}.
\bibitem{S}
S.~Schubr, \emph{Negative edge correlation across a three-terminal
forest interface}, preprint, edition~15, 16 December 2026.
\href{https://doi.org/10.5281/zenodo.25313022}{doi:10.5281/zenodo.25313022}.
\end{thebibliography}
\end{document}